\documentclass[preprint,11pt,number,sort&compress]{elsarticle}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newtxtext,newtxmath}
\usepackage{microtype,booktabs,enumitem,tikz}
\usepackage{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\journal{Discrete Mathematics}
\hypersetup{pdftitle={Growth rates of saturation numbers for infinite families of hypergraphs},
  pdfauthor={Xuanyu Cao and Chunxiang Wang},
  pdfkeywords={saturation number, uniform hypergraphs, forbidden families, antichains}}

\newtheorem*{problem}{Problem}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{claim}{Claim}
\newtheorem*{corollary}{Corollary}

\newenvironment{claimproof}
  {\begin{proof}[Proof of Claim~\theclaim]}
  {\end{proof}}

\newcommand{\cD}{\mathcal D}
\newcommand{\cA}{\mathcal A}
\newcommand{\R}{\mathcal R}

\DeclareMathOperator{\sat}{sat}
\newcommand{\F}{\mathcal F}
\newcommand{\C}{\mathcal C}
\newcommand{\B}{\mathcal B}
\newcommand{\cH}{\mathcal H}
\newcommand{\U}{\mathcal U}
\newcommand{\ce}[1]{\lceil #1\rceil}
\newcommand{\fl}[1]{\lfloor #1\rfloor}
\setlist{topsep=4pt,itemsep=2pt,parsep=0pt,leftmargin=*}
\begin{document}
\begin{frontmatter}

\title{Growth rates of saturation numbers
for infinite families of hypergraphs}
\author[ccnu]{Xuanyu Cao}
\ead{2025112111@mails.ccnu.edu.cn}
\author[lab]{Chunxiang Wang\corref{cor}}
\ead{wcxiang@mail.ccnu.edu.cn}
\cortext[cor]{Corresponding author.}

\affiliation[ccnu]{organization={School of Mathematics and Statistics, Central China Normal University},
  addressline={152 Luoyu Road}, city={Wuhan}, postcode={430079}, country={China}}
\affiliation[lab]{organization={School of Mathematics and Statistics, Hubei Key Laboratory of Mathematical Sciences, Central China Normal University},
  addressline={152 Luoyu Road}, city={Wuhan}, postcode={430079}, country={China}}

\begin{abstract}
For a family $\F$ of $k$-uniform hypergraphs, let $\sat(n,\F)$ be
the minimum number of edges in a maximal $\F$-free hypergraph on
$n$ vertices. Pikhurko asked whether the bound $O(n^{k-1})$ for
finite families extends to infinite families. For every $k\ge3$
and $1<\alpha<k$, we construct a fixed infinite antichain $\F$
without isolated vertices for which $\sat(n,\F)=\fl{n^\alpha}$
for all sufficiently large $n$. Taking $\alpha>k-1$ answers the
question in the negative. Conversely, for every $k\ge2$ and every
nonempty family $\F$ whose members have at least one edge, we prove
$\sat(n,\F)=O(n^{k-\gamma})$ for some $\gamma=\gamma(k,\F)>0$.
For $k\ge3$ the exponents attainable in $\sat(n,\F)=\Theta(n^\alpha)$
by infinite antichains form $[0,k)$. Excluding isolated vertices
from the forbidden hypergraphs removes precisely the interval $(0,1)$.
\end{abstract}
\end{frontmatter}
\thispagestyle{empty}

\section{Introduction}

All hypergraphs in this paper are finite and simple. A \emph{$k$-graph}
is a $k$-uniform hypergraph. For a $k$-graph $G$, let $V(G)$ and
$E(G)$ denote its vertex set and edge set, and write $v(G)=|V(G)|$
and $e(G)=|E(G)|$. For $S\subseteq V(G)$, let $G[S]$ denote the
subgraph induced by $S$. We write $[n]=\{1,\ldots,n\}$, with
$[0]=\varnothing$, and $\binom Sk$ for the family of $k$-subsets
of $S$. The complete $k$-graph on $t$ vertices is denoted by
$K_t^{(k)}$.

We say that $G$ contains $F$ if there is an injection from $V(F)$
to $V(G)$ mapping every edge of $F$ to an edge of $G$. The injection
is defined on all vertices of $F$, including its isolated vertices.
An \emph{extension} of $G$ is a $k$-graph on $V(G)$ containing all
edges of $G$. For a missing edge $e$ of $G$, write $G+e$ for the
extension obtained by adding $e$.

Let $\F$ be a nonempty family of $k$-graphs, each with at least one
edge. A $k$-graph $G$ is \emph{$\F$-free} if it contains no member
of $\F$. It is \emph{$\F$-saturated} if it is $\F$-free and $G+e$
contains a member of $\F$ for every missing edge $e$. The
\emph{saturation number} of $\F$ is
\(
   \sat(n,\F)=\min\{e(G):v(G)=n,\ G\text{ is }\F\text{-saturated}\}.
\)
We call $\F$ an \emph{antichain} if no two distinct members are
comparable under containment. The family $\F$ is fixed as $n$ varies.

For $n\ge t>k\ge2$, Erd\H{o}s, Hajnal and Moon~\cite{EHM64}
for $k=2$ and Bollob\'as~\cite{B65} for general $k$ proved that
\[
  \sat(n,\{K_t^{(k)}\})=\binom nk-\binom{n-t+k}{k}
          \sim(t-k)\binom n{k-1}\qquad\text{for fixed }t,k.
\]
For the star formed by all edges of $K_t^{(k)}$ containing a fixed
vertex, the leading term is half as large. This was proved for
$t=k+1$ by Erd\H{o}s, F\"uredi and Tuza~\cite[Theorem~2]{EFT91}
and for all $t>k$ by Pikhurko~\cite[Theorem~1]{P00}.

Tuza~\cite{T88} conjectured that $\sat(n,\{F\})=O(n^{k-1})$
for every fixed $k$-graph $F$. For ordinary graphs, K\'aszonyi
and Tuza~\cite{KT} proved that $\sat(n,\F)=O_{\F}(n)$ for every
family, finite or infinite. For general $k$, Pikhurko~\cite[Theorem~2.1
and Corollary~2.1]{P99} proved that $\sat(n,\F)=O_{\F}(n^{k-1})$
whenever the independence numbers of the members of $\F$ are
bounded. This includes every finite family.

Even for finite families, the order of the saturation number may
vary along subsequences. For every $k\ge3$, Behague~\cite[Theorem~3]{Beh18}
constructed a finite family for which $\sat(n,\F)$ is $O(n)$ along
one subsequence and $\Omega(n^{k-1})$ along another. Linear growth
also occurs for individual forbidden hypergraphs. English, Kostochka
and Zirlin~\cite{EKZ} proved linear bounds for the $3$-uniform loose
$3$-cycle. For the $4$-graph consisting of two edges meeting in one
vertex, Cambie and Salia~\cite[Theorem~3]{CS} obtained the exact
value $n-3$ for $n\ge9$.

For ordinary graphs, Calbet and Freschi~\cite[Corollary~1]{CF}
proved that for every eventually nondecreasing integer sequence
$(s_n)$ with $s_n\to\infty$ and $s_n=O(n)$ there is a family $\F$
with $\sat(n,\F)=s_n$ for all sufficiently large $n$.

For $k\ge3$, Pikhurko asked whether the upper bound for finite
families extends to infinite families~\cite[after Corollary~2.1]{P99},
\cite[Problem~1]{P04}. The following problem also appears in the
survey of Currie, Faudree, Faudree and Schmitt~\cite[Question~4]{CFFS}.

\begin{problem}[Pikhurko]
Does $\sat(n,\F)=O_{k,\F}(n^{k-1})$ hold for every infinite family
$\F$ of $k$-graphs?
\end{problem}

We answer this question in the negative for every $k\ge3$. In fact,
we can prescribe the exact saturation number for all sufficiently
large $n$.

\begin{theorem}\label{thm:exact}
Let $k\ge3$ and $1<\alpha<k$. There is an infinite antichain $\F$
of $k$-graphs without isolated vertices such that, for all
sufficiently large $n$,
\(                       \sat(n,\F)=\fl{n^\alpha}.
\)
\end{theorem}

Taking $k-1<\alpha<k$ gives $\sat(n,\F)/n^{k-1}\to\infty$.
For example, a fixed family of triple systems has saturation number
$\fl{n^{5/2}}$ for all sufficiently large $n$. Although the exponent
can approach $k$ as the family varies, it stays bounded away from
$k$ for each fixed family.

\begin{theorem}\label{thm:power}
Let $k\ge2$ and let $\F$ be a nonempty family of $k$-graphs, finite
or infinite. There is a member $F_*\in\F$ such that
\[
        \sat(n,\F)=O_{k,\F}(n^{k-\gamma}),\qquad
        \gamma=\frac{1}{1+v(F_*)^{k-1}}.
\]
More precisely, for all sufficiently large $n$ there is an
$n$-vertex $\F$-free $k$-graph $G_n$ such that every $F_*$-free
extension of $G_n$ has $O_{k,\F}(n^{k-\gamma})$ edges.
\end{theorem}

The same $F_*$ works for every sufficiently large $n$. The
saturation bound follows by taking any $\F$-saturated extension
of $G_n$. For $k=2$ the linear bound of K\'aszonyi and Tuza is
stronger. For $k=1$, any $F\in\F$ limits an $\F$-free graph on at
least $v(F)$ vertices to at most $e(F)-1$ edges.

Theorems~\ref{thm:exact} and~\ref{thm:power} settle the possible
exponents above one. Below the linear scale the answer depends on
whether the forbidden hypergraphs may have isolated vertices.

\begin{theorem}\label{thm:spectrum}
For $k\ge3$, the set of real exponents $\alpha$ for which
$\sat(n,\F)=\Theta(n^\alpha)$ for some infinite antichain $\F$ of
$k$-graphs is
\[
 \begin{cases}
    [0,k) & \text{if isolated vertices are allowed in members of }\F,\\
    \{0\}\cup[1,k) & \text{if no member of }\F\text{ has an isolated vertex}.
 \end{cases}
\]
\end{theorem}

The first two theorems require different extension arguments.
For Theorem~\ref{thm:exact} we need a class in which every graph
of large order has an extension with many edges. For
Theorem~\ref{thm:power} we need one starting graph of each large
order whose extensions have few edges. Section~\ref{sec:lemmas}
provides the lemmas for both arguments. We prove the three theorems
in Section~\ref{sec:proofs}.

\section{Preliminary lemmas}\label{sec:lemmas}

The first three lemmas will be used in the proof of
Theorem~\ref{thm:exact}. We seek a class of $k$-graphs in which
every member of sufficiently large order admits an extension with
many edges, although the class excludes a fixed clique. We first
work on a ground set of size at most $N$. The key is to add many
edges on large subsets while keeping the induced graphs on small
subsets sufficiently sparse.

We identify a hypergraph with its edge set when the vertex set is
clear. All classes are closed under isomorphism, and all logarithms
are to base two. A \emph{face} of a $k$-set $e$ is
a member of $\partial e=\binom e{k-1}$. To represent a $k$-graph $H$
on $V$, choose two distinct faces of each edge and assign the pair
one of $q$ colours. The resulting $q$ ordinary graphs on
$\binom V{k-1}$ form a \emph{representation} of $H$. Each pair
determines its edge by union. Consequently, restricting the colour
graphs to $\binom S{k-1}$ represents $H[S]$.

For parameters $q,K$ and a real $N\ge1$, let $\R_N$ consist of
the $k$-graphs admitting a representation in which each colour graph
has maximum degree at most $K$ and girth greater than $4k\log N$.
A forest has infinite girth. These classes are closed under taking
subgraphs and disjoint unions, and $\R_N\subseteq\R_{N'}$ for
$N\ge N'\ge1$. The parameter $N$ controls the girth requirement,
independently of the number of vertices.

\begin{lemma}\label{lem:local}
For $k\ge3$ and $k-1<\beta<k$, there are integers $q,K,N_0\ge1$
and a real $0<a<1/3$ with the following property. Put $c=1/(16k!)$.
For any integer $N\ge N_0$ and $H\in\R_N$ on $V$ with $|V|\le N$,
there are sets $A(S)\subseteq\binom Sk$, one for each $S\subseteq V$,
such that
\begin{enumerate}[label=\textup{(\alph*)},ref=\alph*]
\item\label{a:mon}
$A(S)[T]\subseteq A(T)$ whenever $T\subseteq S$.
\item\label{a:small}
If $|T|\le N^a$, then $H[T]\cup A(T)\in\R_{N^a}$.
\item\label{a:large}
If $m=|S|\ge N^{1/3}$ and $D\subseteq\binom S{k-1}$ has size at
most $c m^{k-1}$, then at least $m^\beta$ edges $e\in A(S)$
satisfy $\partial e\cap D=\varnothing$.
\end{enumerate}
When $H$ is edgeless we may take $A(S)=A(V)[S]$ for every $S$.
\end{lemma}

\begin{proof}
Put $\eta=(k-\beta)/4$, choose an integer $L>2k/\eta$, and set
$q=2kL$ and $K=64q\,k!$. Fix $0<a<1/3$ so small that
\(                   ka+8ka\log(qK+1)<\eta/4.
\)
Take $N$ sufficiently large and put $R=\ce{4ka\log N}$.
Fix a representation witnessing $H\in\R_N$ and write $\Gamma$
for the union of its colour graphs. For any set $D$ of faces let
$B_r(D)$ consist of the faces at distance at most $r$ from $D$ in
$\Gamma$. Since $\Delta(\Gamma)\le qK$,
\[
 |B_{2R}(D)|\le N^{ka}(qK+1)^{2R}\le N^{\eta/4}
                 \qquad\text{whenever } |D|\le N^{ka}.
\]

To construct the sets $A(S)$ simultaneously, include each $k$-set
of $V$ in a random $k$-graph $Q$ independently
with probability $p=N^{-\eta}$. For $S\subseteq V$, retain in $A(S)$
those $e\in Q[S]$ whose faces are pairwise at distance greater than
$R$ in $\Gamma$ and have degree less than $K$ in every colour graph
restricted to $\binom S{k-1}$. Distances are always measured in the
original $\Gamma$, while degrees can only decrease on restriction.
This proves~\textup{(\ref{a:mon})}. If $H$ is edgeless, then
$A(S)=Q[S]$. In general $A(S)$ is disjoint from $H[S]$, since two
faces of each edge of $H$ are adjacent in $\Gamma$.

We first show that~\textup{(\ref{a:large})} holds with probability
$1-o(1)$. Fix $S$ and $D$ as in that condition. Each colour graph on
$\binom S{k-1}$ has at most $2\binom m{k-1}$ edges. Otherwise,
successively deleting vertices of degree at most two leaves a
nonempty graph of minimum degree at least three. Set
$r=\ce{k\log m}$. Since the girth is greater than $4k\log N\ge2r$,
the nonbacktracking walks of length $r$ from a fixed vertex have
distinct endpoints. There are at least
$3\cdot2^{r-1}>\binom m{k-1}$ such walks, a contradiction.
It follows that at most $(4q/K)\binom m{k-1}\le cm^{k-1}$ faces
have degree $K$ in some colour.

These faces and the faces in $D$ exclude at most $2cm^k$ candidate
edges. Each of the at most $m^{k-1}$ faces in $S$ has at most
$N^{\eta/4}$ faces within distance $R$ by the bound on ball sizes.
Since a pair of distinct faces determines at most one $k$-set,
this excludes at most $m^{k-1}N^{\eta/4}=o(m^k)$ further sets. At least $m^k/(2k!)$
candidates remain. If $X$ counts those selected for $Q$, then
\[
 \Pr(X<m^\beta)
 \le 2^{m^\beta}\mathbb E[2^{-X}]
 \le 2^{m^\beta}(1-p/2)^{m^k/(2k!)}
 \le 2^{m^\beta-pm^k/(4k!)} .
\]
Uniformly for $m\ge N^{1/3}$, we have $pm^{k-\beta}\ge N^{\eta/3}$
and $m\log N+m^{k-1}=o(m^\beta)$. There are at most
$N^m2^{m^{k-1}}$ choices of $S,D$ for each $m$. A union bound over
these choices and over $m$ gives failure probability at most
$N2^{-N^{\beta/3}}=o(1)$.

For~\textup{(\ref{a:small})} we require that every set $D$ of $t$
faces with $1\le t\le N^{ka}$ satisfy
\(
       \big|\{e\in Q:|\partial e\cap B_{2R}(D)|\ge2\}\big|<Lt .
\)
Since $|B_{2R}(D)|\le N^{\eta/4}$, at most $N^{\eta/2}$ candidate
edges have two faces in this ball. Any $Lt$ distinct candidates
belong to $Q$ with probability $p^{Lt}$. Thus the probability of
failure for some $D$ is at most
\[
 \sum_{1\le t\le N^{ka}} N^{(k-1)t}(N^{\eta/2}p)^{Lt}
 \le\sum_{t\ge1}N^{(k-1-\eta L/2)t}=o(1).
\]
We may therefore fix a choice of $Q$ satisfying this requirement
and~\textup{(\ref{a:large})}.

Fix $T$ with $|T|\le N^a$. To represent $H[T]\cup A(T)$, we
delete the edges of $A(T)$ one by one, choosing a pair of faces
at each deletion, and colour the pairs in reverse order. For any
nonempty set $J$ of remaining edges, count each face once per edge
of $J$ containing it. A face is \emph{heavy} if its radius-$R$
ball contains at least $q/2$ of the $k|J|$ occurrences.

Let $D$ be a maximal set of heavy faces at pairwise distance greater
than $2R$. Their radius-$R$ balls are disjoint. Since $q=2kL$,
$L\ge1$ and $J\subseteq A(T)\subseteq Q[T]\subseteq\binom Tk$,
\[
 t=|D|\le\frac{2k|J|}{q}=\frac{|J|}{L}\le |J|
        \le\binom{|T|}{k}\le |T|^k\le N^{ka}.
\]
By maximality, every heavy face lies in $B_{2R}(D)$. If every edge
of $J$ had two heavy faces, then $1\le t\le N^{ka}$ and every edge
of $J$ would have two faces in $B_{2R}(D)$. Our choice of $Q$ would
give $|J|<Lt\le|J|$, a contradiction. Thus some edge has at most
one heavy face. Since $k\ge3$, record two of its nonheavy faces,
delete the edge and recompute the multiplicities.

Reinsert the edges in reverse order. For each edge, colour its
recorded pair so that no previously reinserted pair of that colour
has an endpoint within distance $R$ of either recorded face. Just
before the edge was deleted, all previously reinserted edges were
present. The two balls then contained at most $q/2-1$ occurrences
each, so at most $q-2$ colours are excluded.

In each colour the new pairs form a matching. Their endpoints had
degree less than $K$ in the restricted colour graph, so the maximum
degree remains at most $K$. A monochromatic cycle of length at most
$R$ must contain a new pair, since $R\le4k\log N$ for large $N$.
If there is only one new pair, its endpoints are joined by an old
path of length less than $R$, contrary to the definition of $A(T)$.
If there are two or more, an old path between two consecutive new
pairs contradicts the colour choice for the later pair. Hence every
colour has girth greater than $R\ge4k\log(N^a)$. This proves
$H[T]\cup A(T)\in\R_{N^a}$, as required.
\end{proof}

To allow the addition of a prescribed disjoint graph, we apply
Lemma~\ref{lem:local} inside each part of a partition and once
more to supply edges across the parts.

\begin{lemma}\label{lem:block}
Keep the parameters of Lemma~\ref{lem:local}. For each sufficiently
large integer $N$, there is a subgraph-closed class $\B_N$ of
$k$-graphs of order at most $N$, containing the empty graph, with
the following properties.
\begin{enumerate}[label=\textup{(\roman*)},ref=\roman*]
\item\label{b:small}
If $G\in\B_N$ and $v(G)\le N^a$, then $G\in\R_{N^a}$.
\item\label{b:union}
If $G\in\B_N$ and $H\in\R_N$ are disjoint and $v(G)+v(H)\le N$,
then $G\cup H\in\B_N$.
\item\label{b:large}
Every $G\in\B_N$ of order $m\ge\sqrt N/2$ has an extension in
$\B_N$ with at least $(cm)^\beta$ edges.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:local} to the edgeless graph on $[N]$ and fix
the resulting family $A_0$ with $A_0(S)=A_0([N])[S]$. Take a
partition $\mathcal P$ of $S\subseteq[N]$. For each part $U$
choose $H_U\in\R_N$ on $U$ and a family $A_U$ satisfying
Lemma~\ref{lem:local}\textup{(\ref{a:mon})--(\ref{a:large})} for $H_U$.
On $S$ take the graph with edge set
\[
 \bigcup_{U\in\mathcal P}\big(H_U\cup A_U(U)\big)
 \ \cup\
 \{e\in A_0(S): |e\cap U|\le1\text{ for each }U\in\mathcal P\}.
\]
Let $\B_N$ consist of all subgraphs of these graphs over all
choices and relabellings. The empty partition is allowed.

Each member of $\B_N$ has such a description on its own vertex
set, with some edges possibly omitted. To see this, restrict the
partition to the smaller vertex set and discard empty parts.
For each surviving part $U'\subseteq U$, take $H_U[U']$ and keep the values
of $A_U$ on subsets of $U'$. The three conditions still hold for
the same $N$, and $A_U(U)[U']\subseteq A_U(U')$. The cross edges
survive because $A_0(S)$ is induced by $S$ in $A_0([N])$.

For~\textup{(\ref{b:small})}, fix $G\in\B_N$ on $S$ with
$|S|\le N^a$. Let $G_\times$ consist of the edges of $G$ meeting
more than one part of $\mathcal P$. By construction,
$G[U]\subseteq H_U\cup A_U(U)$ for each $U\in\mathcal P$, and
$G_\times\subseteq A_0(S)$. Lemma~\ref{lem:local}\textup{(\ref{a:small})}
puts both $H_U\cup A_U(U)$ and $A_0(S)$ in $\R_{N^a}$. By closure
under subgraphs, we may take representations of $G[U]$ and
$G_\times$ in $\R_{N^a}$.

All faces used for $G[U]$ lie in $U$. Every edge of $G_\times$ meets
each part at most once, so each of its faces meets at least two parts
since $k-1\ge2$. Thus the sets of faces used are pairwise disjoint.
For each $i=1,\ldots,q$, take the disjoint union of the $i$th colour graphs
on the faces they use. The resulting $q$ graphs have maximum degree at most $K$
and girth greater than $4k\log(N^a)$. Together they represent exactly the edges of $G$, once each.

Next suppose $G\in\B_N$ and $H\in\R_N$ are disjoint and have at
most $N$ vertices in total. Keep the labels of $G$ in its description
and assign distinct unused labels in $[N]$ to the vertices of $H$.
If $H$ has any vertices, add them as one
new part with underlying graph $H$ and choose its additional edges
by Lemma~\ref{lem:local}. Enlarging $S$ preserves every old edge of
$A_0(S)$ across the parts. Omitting unwanted edges gives
\textup{(\ref{b:union})}.

Finally, let $m=|S|\ge\sqrt N/2$. We find enough edges either
within a single part or across distinct parts. If $|U|\ge cm$ for
some part $U$, then
$|U|\ge N^{1/3}$ for large $N$. By
Lemma~\ref{lem:local}\textup{(\ref{a:large})} with $D=\varnothing$,
the set $A_U(U)$ has at least $|U|^\beta$ edges.
Otherwise, let $D$ consist of all faces containing two vertices
of a common part. Then
\[
 |D|\le m^{k-3}\sum_{U\in\mathcal P}\binom{|U|}2
       \le cm^{k-1}.
\]
Every pair of vertices of a $k$-set lies together in a face, as
$k\ge3$. Thus any edge avoiding $D$ meets each part at most once.
Applying Lemma~\ref{lem:local}\textup{(\ref{a:large})} to $A_0(S)$
gives at least $m^\beta$ such edges. In either case, restoring
all the edges allowed by the chosen partition gives the required
extension.
\end{proof}

The classes $\B_N$ depend on $N$. To obtain a single class valid
at all sufficiently large orders, we choose a sequence of values of
$N$ so that a graph at one order is small enough for the first
property of Lemma~\ref{lem:block} at a later order.

\begin{lemma}\label{lem:large}
For $k\ge3$ and $k-1<\tau<k$, there is a class $\C$ of $k$-graphs
closed under taking subgraphs and adding isolated vertices, containing
all edgeless graphs and excluding some complete $k$-graph, such that
every member of $\C$ of sufficiently large order $m$ has an extension
in $\C$ with at least $m^\tau$ edges.
\end{lemma}

\begin{proof}
Choose $\tau<\beta<k$ and apply Lemmas~\ref{lem:local}
and~\ref{lem:block} with this value of $\beta$.
Let $q,K,a,c$ be as in Lemma~\ref{lem:local}. Choose a positive
integer $d$ with $2^{-d}\le a$, and then an integer $t$ so large
that
\[
                \frac{dqK}{2}\binom t{k-1}<\binom tk .
\]
Take $N_0$ sufficiently large for Lemma~\ref{lem:block} and for
$N_0^a\ge t$. Put $N_j=N_0^{2^j}$ for $j\ge0$. The choice of $d$
ensures that $N_{j-d}\le N_j^a$ and $N_{j+d}^a\ge N_j$ for $j\ge d$.

Choose a finite set of indices $j\ge0$ and one $G_j\in\B_{N_j}$
for each chosen index. Require the $G_j$ with indices in the same
residue class modulo $d$ to be vertex-disjoint. Graphs from
different residue classes may share vertices. Let $\C$ consist of
all subgraphs of such unions, with any number of isolated vertices
added. The empty union is allowed. Both required closure properties
are immediate.

To see that $\C$ excludes $K_t^{(k)}$, fix any $t$ vertices.
The edges on these vertices from one residue class form a member
of $\R_t$. Indeed, $t\le N_j^a$ for all $j$, so this follows from
Lemma~\ref{lem:block}\textup{(\ref{b:small})}, the nesting of
the classes $\R_N$ and closure under disjoint unions. In one
representation each colour contributes at most
$K\binom t{k-1}/2$ edges by the degree bound. Thus the total over
all $q$ colours and all $d$ residue classes is at most
$(dqK/2)\binom t{k-1}<\binom tk$, by our choice of $t$.

We next prove the extension property. Take $G\in\C$ of sufficiently
large order $n$ and restrict each
$G_i$ in a description of $G$ to its vertices in $V(G)$. Choose
$j$ least with $N=N_j\ge n$. Then $j\ge d$ and $\sqrt N<n\le N$.
We change only the residue class of $j$ modulo $d$.

For indices $i<j$ in this residue class leave $G_i$ unchanged
and set its vertices aside. Since $N_{i+1}=N_i^2$, the number
of vertices set aside is at most
\(
      \sum_{i=0}^{j-d} N_i\le 2N_{j-d}
       =2N^{2^{-d}}\le 2N^a=o(n).
\)
For indices $i>j$ in the same residue class, $i\ge j+d$, whence
\(
             N_i^a=N^{a2^{i-j}}\ge N\ge n\ge v(G_i).
\)
By Lemma~\ref{lem:block}\textup{(\ref{b:small})},
$G_i\in\R_{N_i^a}\subseteq\R_N$. These graphs, together with the
vertices unused in this residue class as isolated vertices, form
a disjoint union in $\R_N$.

Combine this union with $G_j$ (the empty graph if absent) using
Lemma~\ref{lem:block}\textup{(\ref{b:union})}. We obtain a member
of $\B_N$ on the remaining $m\ge n/2>\sqrt N/2$ vertices. By
part~\textup{(\ref{b:large})} of the same lemma it has an extension
in $\B_N$ with at least $(cm)^\beta$ edges. Use this extension at
index $j$ in place of all graphs of index at least $j$ in this
residue class. It avoids the vertices set aside, so the disjointness
condition still holds. All original edges are retained, and the
new graph has at least $(cn/2)^\beta\ge n^\tau$ edges for large
$n$, since $\beta>\tau$.
\end{proof}

Lemma~\ref{lem:large} will give the lower bound in
Theorem~\ref{thm:exact}. For the upper bound in
Theorem~\ref{thm:power} we need to place many copies of a fixed
hypergraph in a larger one while prescribing the images of certain
vertices. We use an order on the vertices to specify these images.

An \emph{ordered $d$-graph} has a linear order on its vertices.
Embeddings between ordered graphs preserve the order. In the next
lemma and its proof every class of ordered $d$-graphs is closed
under taking ordered subgraphs and contains all edgeless ordered
$d$-graphs, including the graph of order zero. We call such a class
\emph{proper} if it omits some ordered $d$-graph.

A \emph{marked sequence} $P=(P_m)_{m\ge0}$ in such a class consists
of ordered graphs $P_m$ with $m$ marked vertices and possibly some
unmarked vertices. Every increasing injection $f:[m]\to[t]$ must
extend to an embedding $P_m\hookrightarrow P_t$ sending mark $j$
to mark $f(j)$ for $j\in[m]$. Unmarked vertices may map to marks
outside the prescribed image.

For an ordered $d$-graph $G$, write $P[G]$ for the result of adding
the edges of $G$ to the marks of $P_{v(G)}$ in order. Every embedding
$G\hookrightarrow G'$ induces one from $P[G]$ to $P[G']$ via the
prescribed injection on the marks.

\begin{lemma}\label{lem:insertion}
Let $d\ge1$ and let $\cD$ be a proper class of ordered $d$-graphs.
If an ordered $d$-graph $G$ satisfies $P[G]\in\cD$ for every marked
sequence $P$ in $\cD$, then $G$ is edgeless.
\end{lemma}

\begin{proof}
Let $\U$ consist of those ordered $d$-graphs $G$ for which
$P[G]\in\cD$ for every marked sequence $P$ in $\cD$. The embedding
property of insertion shows that $\U$ is closed under ordered
subgraphs. It contains all edgeless graphs. Taking $P_m$ edgeless
on its $m$ marks gives $\U\subseteq\cD$.

We first show that $\U$ is \emph{closed under insertion}. This
means that $Q[G]\in\U$ whenever $G\in\U$ and $Q$ is a marked
sequence in $\U$. Fix such a sequence $Q$ and a marked sequence $P$
in $\cD$. Since $Q_m\in\U$, we have $P[Q_m]\in\cD$.
Mark precisely the images of the marks of $Q_m$ in $P[Q_m]$.
The resulting graphs form a marked sequence $P[Q]$ in $\cD$.
Indeed, an increasing injection on the marks extends first to an embedding
of $Q_m$ in $Q_t$ and then, using the images of all vertices of
$Q_m$, to an embedding of $P[Q_m]$ in $P[Q_t]$. For $G\in\U$ of
order $m$, both orders of insertion add the same edges to
$P_{v(Q_m)}$. Thus
\(
                    P[Q[G]]\cong (P[Q])[G]\in\cD.
\)
As $P$ was arbitrary, $Q[G]\in\U$.

We next prove by induction on $d$ that any class $\cA$ closed
under insertion and containing a graph with an edge contains
every ordered $d$-graph. This will prove the lemma because
$\U\subseteq\cD$ and $\cD$ is proper.

Suppose first that $d=1$.
Then $\cA$ contains the one-vertex graph with a singleton
edge. For fixed $m$, insert this graph into the edgeless sequence
whose $j$th term consists of $j$ marks followed by $m$ unmarked
vertices. This gives a singleton edge followed by $m$ isolated
vertices. Mark the isolated vertices and let $m$ vary. Inserting
a graph into this sequence adds a new first vertex with its
singleton edge. Repetition gives all complete $1$-graphs,
and taking subgraphs gives all $1$-graphs.

Suppose now that $d\ge2$. For an ordered $(d-1)$-graph $J$, let
$C(J)$ be the $d$-graph obtained by adding a new first vertex $x$
and taking the edges $\{x\}\cup e$ for $e\in J$. Put
$\cA'=\{J:C(J)\in\cA\}$. Then $\cA'$ is closed under ordered
subgraphs and contains all edgeless graphs. Since $\cA$
contains a single edge on $d$ vertices, $\cA'$ contains a single
edge on $d-1$ vertices. We show that $\cA'$ is closed under insertion.

The difficulty is to combine all edges through the same new
vertex while retaining the prescribed order of the marks.
Let $Q$ be a marked sequence in $\cA'$. The graphs $C(Q_m)$, with
only the marks of $Q_m$ retained, form a marked sequence in
$\cA$. Let $R_0$ be the graph of order zero. Given $R_i$,
put $u_i=v(R_i)$ and insert $R_i$ into this sequence to obtain
\(            R_{i+1}=C(Q_{u_i})\cup R_i\in\cA,
\)
where we identify the vertices of $R_i$ in order with the $u_i$
marks of $Q_{u_i}$. In $R_{i+1}$ we mark the new first vertex
and the $i$ marks of $R_i$ (see Figure~\ref{fig:marks}).

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
 \node[anchor=east] at (1.1,1.42) {$R_i$};
 \node[anchor=east] at (1.1,.51) {$Q_{u_i}$};
 \node[anchor=east] at (1.1,-.49) {$R_{i+1}$};
 \draw[black!32] (3,1.42)--(10.5,1.42);
 \draw[black!32] (2.65,.51)--(11.1,.51);
 \draw[black!32] (1.95,-.49)--(11.1,-.49);
 \foreach \x in {3,4.7,7.1,8.5,10.5}{
    \draw[dashed,black!48] (\x,1.42)--(\x,-.49);
    \node[fill=black,circle,inner sep=2.5pt] at (\x,.51){};
    \foreach \y in {1.42,-.49}{
        \node[draw=black!60,fill=white,circle,inner sep=2.4pt] at (\x,\y){};
    }}
 \foreach \x in {3,7.1,10.5}{
    \foreach \y in {1.42,-.49}{
        \node[fill=black,circle,inner sep=2.7pt] at (\x,\y){};
    }}
 \foreach \x in {2.70,5.4,6.32,9.65,11.1}{
    \foreach \y in {.51,-.49}{
      \node[draw=black!60,fill=white,circle,inner sep=2.4pt] at (\x,\y){};
    }}
 \node[fill=black,circle,inner sep=2.8pt] at (1.95,-.49){};
 \node[above,text=black] at (1.95,-.46){$x$};
 \node[anchor=west,text=black!85] at (11.58,1.42){$i=3$};
 \node[anchor=west,text=black!85] at (11.58,.51){$u_i=5$};
 \node[anchor=west,text=black!85] at (11.58,-.49){$i+1=4$};
\end{tikzpicture}
\caption{The construction of $R_{i+1}$ when $i=3$ and $u_i=5$.
Filled circles denote the marked vertices in each row. The dashed
lines indicate the identifications. The new apex $x$ is the first
marked vertex of $R_{i+1}$.}
\label{fig:marks}
\end{figure}

In order to insert a graph into the sequence $(R_i)$, we must
verify that it is a marked sequence. Given an increasing injection
$f:[i]\to[t]$, we proceed by induction on $t$. The case $i=0$ is
immediate. If $f(1)>1$, embed $R_i$ in
$R_{t-1}$ according to $j\mapsto f(j)-1$ and use the copy of
$R_{t-1}$ in $R_t$. If $f(1)=1$, first embed $R_{i-1}$ in
$R_{t-1}$ according to $j\mapsto f(j+1)-1$. The images of all
vertices of $R_{i-1}$ determine an increasing injection
$[u_{i-1}]\to[u_{t-1}]$. Extend this injection to an embedding of
$Q_{u_{i-1}}$ in $Q_{u_{t-1}}$ and map the new first vertex of
$R_i$ to that of $R_t$. The two maps agree on all vertices of
$R_{i-1}$, as required.

We can now prove that $Q[J]\in\cA'$ for every $J\in\cA'$.
Write $m=v(J)$. Inserting $C(J)$ into the marked sequence
$R=(R_i)$ gives $R[C(J)]\in\cA$. We show that
\(                C(Q[J])\rightarrow R[C(J)].
\)
In the construction of $R_{m+1}$, the $u_m$ marks of $Q_{u_m}$
are identified with the vertices of $R_m$. Send the $m$ marks
of $Q_m$, in order, to the marks of $R_m$. This prescription
extends to an embedding of $Q_m$ in $Q_{u_m}$. Map the first
vertex of $C(Q[J])$ to the first vertex of $R_{m+1}$. The edges
arising from $Q_m$ are present in $C(Q_{u_m})$, and the insertion
of $C(J)$ supplies those arising from $J$. Thus
$C(Q[J])\in\cA$, so $Q[J]\in\cA'$.

By induction, $\cA'$ contains every ordered $(d-1)$-graph.
In the construction of $R_i$, take each $Q_m$ to be complete on
its $m$ marks with no other vertices. At each step we add all
edges through the new first vertex and retain all old edges.
Thus $R_i$ is the complete $d$-graph on $i$ vertices for every
$i$. Closure under ordered subgraphs completes the induction.
Applying this conclusion to $\U$ proves the lemma.
\end{proof}

\section{Proofs of the theorems}\label{sec:proofs}

We construct forbidden families by describing their free graphs.
Consider a class of $k$-graphs that contains all edgeless graphs
and is closed under taking subgraphs. The minimal graphs outside
the class, one of each isomorphism type, form an antichain.
Here minimality allows deletion of vertices and edges. Every
graph outside the class contains a minimal one, so the free graphs
are precisely the members of the class. If the class is closed
under adding isolated vertices, no minimal forbidden graph has
one, as we could delete it and then restore it.

To obtain an exact saturation number, we must show that every graph
in the class extends to the desired size and that some graph of
that size is maximal. Lemma~\ref{lem:large} provides many edges
for the first step. For the second, we use a cycle to specify the
vertices on which we limit the number of edges.

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
Choose $\max\{k-1,\alpha\}<\tau<k$. Let $\C$ be the class given
by Lemma~\ref{lem:large}, and fix $t$ such that $K_t^{(k)}\notin\C$.
Choose an integer $h>2t+k$ and put
\(          s_n=\fl{n^\alpha},\;
          a_\ell=s_{h+\ell}-\binom hk-\ell.
\)
The two terms subtracted from $s_{h+\ell}$ count the edges of an
$h$-clique and the $\ell$ edges that will represent a cycle.
Since $1<\alpha<\tau$, we may fix $\ell_0\ge3$ such that
$0\le a_\ell<\ell^\tau$ and the extension property of $\C$ holds
at every order $\ell\ge\ell_0$.

We define a class $\cH$ as follows. For a $k$-graph $G$, choose
$A\subseteq V(G)$ with $|A|\le h$ and put $X=V(G)\setminus A$.
There is no restriction on $G[A]$. We call an edge meeting both
$A$ and $X$ a \emph{mixed edge}. If any mixed edges are present,
they must all meet $A$ in the same $(k-2)$-set $B$. Thus the mixed
edges are exactly
\(
                     B\cup\{x,y\},\; xy\in E(P),
\)
for an ordinary graph $P$ on $X$. We call the $k$-graph formed by
these edges on $B\cup X$ the \emph{cone} over $P$ with core $B$.
If there are no mixed edges, take $P$ edgeless. We allow $P$ to
be either a linear forest (a disjoint union of paths, including
isolated vertices) or a single cycle of length $\ell\ge\ell_0$
together with any number of isolated vertices.

In all cases $X$ must admit a partition into two possibly empty
parts, each inducing a member of $\C$. Edges of $G[X]$ meeting
both parts are unrestricted. If $|A|=h$ and $P$ contains a cycle,
we require that the two parts be the set $Z$ of cycle vertices
and $W=X\setminus Z$, and we impose the additional bound
\(                            e(G[Z])\le a_\ell .
\)
Let $\cH$ consist of all graphs admitting such a description.

\begin{claim}\label{cl:recover}
The class $\cH$ is closed under taking subgraphs and adding isolated
vertices. If $G\in\cH$ contains an $h$-clique on $A'$, then $A=A'$
in every description of $G$. If in addition $P$ contains a cycle,
every extension of $G$ in $\cH$ has the same $A$, $B$ and $P$.
\end{claim}
\begin{claimproof}
Deleting a mixed edge leaves a linear forest, and deleting a
vertex of $A$ leaves fewer than $h$ vertices there. If the deleted
vertex belongs to $B$, all mixed edges disappear. Deleting a cycle
vertex breaks the cycle. In each case the old partition of $X$,
restricted to the remaining vertices, still works. The other
deletions preserve the conditions by closure of $\C$. An isolated
vertex may be added to $X$ outside the cycle, if there is one.

Each part of $X$ contains at most $t-1$ vertices of $A'$, so
$|A'\cap A|\ge h-2(t-1)\ge k-1$. Any vertex of $A'\setminus A$
would form a mixed edge with $k-1$ vertices of $A'\cap A$, a
contradiction. Thus $A'=A$. In any extension, an old mixed edge
now determines $B$. The only allowed graph on $X$ containing a
given cycle consists of that cycle and the remaining isolated
vertices. This fixes $P$ as well.
\end{claimproof}

Let $\F$ be the family of minimal $k$-graphs outside $\cH$, one
of each isomorphism type. By Claim~\ref{cl:recover}, no member of
$\F$ has an isolated vertex. We show first that every $G\in\cH$
of sufficiently large order $n$ has an extension in $\cH$ with
at least $s_n$ edges.

Fix a description of $G$. If $|A|<h$ or $P$ is a linear forest,
the larger part of $X$ has at least $(n-h)/2$ vertices. By
extending the graph induced by that part within $\C$, we obtain
at least $((n-h)/2)^\tau>s_n$ edges. Otherwise, $|A|=h$ and $P$
contains a cycle. Write $w=|W|$. If $w>\ell$, then $w>(n-h)/2$
and we may extend $G[W]$ in the same way.

Suppose now that $w\le\ell$. Extend $G[Z]$ in $\C$ to exactly
$a_\ell$ edges. This is possible since $e(G[Z])\le a_\ell<\ell^\tau$
and we may discard newly added edges. Complete the clique on $A$.
By the definition of $a_\ell$, the number of edges disjoint from
$W$ is now
\(
                    \binom hk+\ell+a_\ell=s_{h+\ell}.
\)
This suffices when $w=0$. For $1\le w\le\ell$, we have
$n=h+\ell+w\le3\ell$ for large $n$. By the mean value theorem,
\[
 s_n-s_{h+\ell}\le1+\alpha w n^{\alpha-1}
        \le1+\alpha w(3\ell)^{\alpha-1}
        \le w\binom{\ell}{k-1}.
\]
The last inequality holds uniformly for $1\le w\le\ell$ because
$\alpha<k$. All edges with one vertex in $W$ and $k-1$ in $Z$
are allowed. Including all of them gives at least $s_n$ edges
in total, proving the lower bound.

To attain equality, take an $h$-clique on $A$ and let the mixed
edges form the cone over a cycle spanning $X$, with core $B$ in
$A$. Put $\ell=n-h$. For $G[X]$ take a member of $\C$ with
$a_\ell$ edges, obtained by extending the edgeless graph and
discarding excess edges. By Claim~\ref{cl:recover}, every extension
in $\cH$ has the same $A$ and the same mixed edges. Since $Z=X$
and $e(G[Z])=a_\ell$, no edge can be added in $X$ either. Thus
$G$ is maximal in $\cH$ and has exactly $s_n$ edges.

It remains to show that $\F$ is infinite. Keep the clique and the
mixed edges, but take a member of $\C$ with $a_\ell+1$ edges on $X$,
which is possible since $a_\ell<\ell^\tau$. Any description would
force the same $A$, $B$ and $P$, so this graph lies outside $\cH$.
Deleting any mixed edge breaks the cycle and leaves a member of
$\cH$, since we may use $X$ and the empty set as the two parts.
Every forbidden subgraph it contains must therefore use all $\ell$
mixed edges. As $\ell$ can be arbitrarily large, $\F$ is infinite.
\end{proof}

For Theorem~\ref{thm:power}, we use Lemma~\ref{lem:insertion}
to find a graph $A$ with a missing edge $e$ for which every
blow-up of $A$ is $\F$-free but some blow-up of $A+e$ contains a
forbidden graph. For any $k$-graph $A$ and integer $b\ge1$, the
\emph{blow-up} $A(b)$ replaces each vertex of $A$ by a class of
$b$ vertices and each edge by all transversals of the corresponding
classes.

\begin{proof}[Proof of Theorem~\ref{thm:power}]
Let $\cD$ consist of the ordered $k$-graphs $A$ for which $A(b)$
is $\F$-free for every positive integer $b$, disregarding the
order. Since embeddings extend to blow-ups, $\cD$ is closed under
ordered subgraphs. It contains all edgeless graphs and omits every
ordering of every member of $\F$.

Apply Lemma~\ref{lem:insertion} to a single edge on $k$ vertices.
It gives a marked sequence $P$ in $\cD$ such that, writing $A=P_k$
and $e$ for the set of its $k$ marks, we have $A+e\notin\cD$.
In particular, $e$ is missing from $A$. Some blow-up of $A+e$
contains a fixed $F_*\in\F$. The copy uses at most $b=v(F_*)$
vertices in each class, including isolated vertices, so
$F_*\subseteq(A+e)(b)$.

To construct $G_n$, set $s=b^{k-1}$, $\gamma=1/(s+1)$ and
$m=\fl{n^\gamma}$. For each $k$-set of marks of $P_m$, choose a
copy of $A$ in $P_m$ mapping $e$ onto that set. Their union $S$
belongs to $\cD$, contains all $m$ marks for $m\ge k$, and has
at most $v(A)\binom mk$ vertices.

The graph $S$ inherits the $m$ marks of $P_m$. Replace each
unmarked vertex of $S$ by a class of $b$ vertices. This uses
$O(m^k)=o(n)$ vertices since $s\ge k$. Distribute the remaining
vertices as evenly as possible among the classes $X_1,\ldots,X_m$
replacing the marks. Each $|X_i|=\Theta(n/m)$ is at least $b$
for large $n$. For every edge of $S$, put all transversals of its
$k$ corresponding classes into $G_n$, and include no other edges.

Put $N=\max_i|X_i|$. Since $N\ge b$, every class of $G_n$ embeds
into the corresponding class of the uniform blow-up $S(N)$.
These injections preserve all transversal edges, so
$G_n\subseteq S(N)\subseteq P_m(N)$. As $P_m\in\cD$, this proves
that $G_n$ is $\F$-free.

Let $H$ be any $F_*$-free extension of $G_n$. Suppose that we can
choose $b$ vertices in each of $k$ distinct classes $X_i$ so that
all transversals of these $k$ sets are edges of $H$. Take the copy
of $A$ chosen for the corresponding $k$ marks and choose $b$
vertices from each of its remaining classes. Even if an unmarked
vertex of $A$ maps to another mark of $P_m$, its class is disjoint
from the $k$ prescribed classes and has at least $b$ vertices.
For every edge of $A$, all transversals of the corresponding
chosen sets belong to $G_n$ by construction. Together with the
assumed transversals for $e$, they give a copy of $(A+e)(b)$ in
$H$, contradicting $F_*\subseteq(A+e)(b)$.

We now bound the number of transversal edges. We give the
counting argument of K\H{o}v\'ari, S\'os and Tur\'an~\cite{KST}
and Erd\H{o}s~\cite{E64} in the form needed here.

\begin{claim}\label{cl:count}
For any $k$ distinct classes $X_i$, the number of transversals
that are edges of $H$ is $O_{k,b}(N^{k-1/s})$.
\end{claim}
\begin{claimproof}
Fix $k$ such classes and pad each to size $N$ with isolated
vertices. Let $p$ be the proportion of the $N^k$ transversals
that are edges. Independently choose an ordered $b$-tuple uniformly
with replacement in each of the first $k-1$ classes and one
uniform vertex in the last class. The probability that all
resulting transversals are edges is at least $p^s$. Indeed, start
with one vertex in each class and replace the vertex in each of
the first $k-1$ classes in turn by a $b$-tuple. Conditional on the
other choices, a success probability $u$ becomes $u^b$. Averaging
and applying Jensen's inequality at each step gives the bound.

The probability of a repetition in some tuple is at most
$(k-1)\binom b2/N$. For any choice of tuples without repetitions,
at most $b-1$ vertices of the last class complete all transversals,
since $b$ such vertices would give the configuration excluded
above. It follows that
\(
            p^s\le\frac{(k-1)\binom b2+b-1}{N}.
\)
Thus the number of transversal edges is
$pN^k=O_{k,b}(N^{k-1/s})$.
\end{claimproof}

We count the remaining edges of $H$ according to the classes
they meet.
There are $O(m^k n^{k-1})$ edges meeting a vertex outside
$\bigcup_i X_i$ and $O(mN^2n^{k-2})=O(n^k/m)$ edges meeting some
$X_i$ at least twice. Applying Claim~\ref{cl:count} to each of
the $\binom mk$ choices of classes gives
\[
 \begin{aligned}
 e(H)&=O_{k,\F}\bigl(m^k n^{k-1}+n^k/m+m^k(n/m)^{k-1/s}\bigr)\\
     &=O_{k,\F}(n^{k-\gamma}).
 \end{aligned}
\]
Indeed, $k\gamma\le1-\gamma$ and $(1-\gamma)/s=\gamma$.
Taking any maximal $\F$-free extension of $G_n$ proves the
saturation bound.
\end{proof}

We can now determine the full set of growth exponents. It remains
to understand the effect of isolated vertices and to construct
infinite antichains for the exponents at most one.

\begin{proof}[Proof of Theorem~\ref{thm:spectrum}]
Since the saturation numbers are integers, they cannot be
$\Theta(n^\alpha)$ for $\alpha<0$. Theorem~\ref{thm:power} excludes
$\alpha\ge k$, and Theorem~\ref{thm:exact} realizes every exponent
in $(1,k)$ without isolated vertices in the forbidden graphs.
For smaller exponents we use the following observation.

\begin{claim}\label{cl:isolates}
Suppose that no member of $\F$ has an isolated vertex. If $G$ is
$\F$-saturated and has at least $k$ isolated vertices, it remains
$\F$-saturated after any number of isolated vertices are added.
\end{claim}
\begin{claimproof}
The enlarged graph $G'$ is $\F$-free. For any missing edge $e$
of $G'$, pair the vertices of $e$ outside $V(G)$ with distinct
isolated vertices of $G$ outside $e$. There are enough, since
at most $|e\cap V(G)|$ of the original isolated vertices lie in
$e$. Interchanging the vertices of each pair defines an automorphism
$\pi$ of $G'$ such that $\pi(e)$ is a missing edge of $G$.
A forbidden copy in $G+\pi(e)$ pulls back to one in $G'+e$.
\end{claimproof}

If $\sat(n,\F)\le(n-k)/k$ for some $n$, a minimum $\F$-saturated
graph of order $n$ has at least $n-k\sat(n,\F)\ge k$ isolated
vertices. Under the hypothesis of Claim~\ref{cl:isolates}, this
gives $\sat(m,\F)\le\sat(n,\F)$ for every $m\ge n$. Consequently,
an unbounded saturation sequence satisfies $\sat(n,\F)>(n-k)/k$
for every $n$. A bounded sequence is eventually nonincreasing by
the same argument, hence eventually constant. This excludes every
exponent in $(0,1)$ when no forbidden graph has an isolated vertex.

\begin{samepage}
The table gives the eventual values in our constructions. Its
last column concerns the forbidden graphs.
\nopagebreak
\begin{center}
\small
\renewcommand{\arraystretch}{1.14}
\begin{tabular*}{.97\linewidth}{@{\extracolsep{\fill}}llll@{}}
\toprule
Exponent & $\sat(n,\F)$ & A graph attaining the minimum & Isolated vertices \\
\midrule
$\alpha=0$ & $2$ & Two disjoint edges and isolated vertices & Avoided \\
$0<\alpha<1$ & $\ce{n^\alpha}$ & A cone over a cycle, with isolated vertices & Required \\
$\alpha=1$ & $n-k+1$ & A cone over a spanning path & Avoided \\
$1<\alpha<k$ & $\fl{n^\alpha}$ & The construction for Theorem~\ref{thm:exact} & Avoided \\
\bottomrule
\end{tabular*}
\end{center}
\end{samepage}

For the remaining examples, we again use cones over ordinary
graphs. If the underlying graph contains a cycle, the
intersection of the edges of the cone corresponding to that cycle
is exactly the core $B$. Thus any cone containing those edges has
the same core. In each construction we include all edgeless graphs
and take the minimal graphs outside the specified class as the
forbidden family.

For $\alpha=1$, take the class of cones over linear forests.
This class is closed under taking subgraphs and adding isolated
vertices. By joining endpoints of distinct components, we can
extend every linear forest to a spanning path. A spanning path
on $n-k+2$ vertices has $n-k+1$ edges, the maximum for a linear
forest of that order. Hence $\sat(n,\F)=n-k+1$ for all large $n$.

To realize $\alpha=0$, enlarge the preceding class by including
all $k$-graphs with at most two edges. Since $k\ge3$, every cone
has a nonempty core. Two disjoint edges together with isolated
vertices therefore form a maximal member of the enlarged class.
For $n\ge2k$ every member with fewer edges extends to one with
two edges. Thus $\sat(n,\F)=2$.

Both classes are closed under taking subgraphs and adding isolated
vertices. For each $\ell\ge3$, a cone over an $\ell$-cycle with no
extra vertices lies outside both classes, since its core is forced
and the underlying graph contains a cycle. Deleting an edge or a
cycle vertex breaks the cycle, and deleting a core vertex removes
all edges. These cones are minimal forbidden graphs for both
classes, so both antichains are infinite and none of their members
has an isolated vertex.

Finally, suppose that $0<\alpha<1$. To obtain a saturation number
of order $n^\alpha$, we allow certain cycles and make their minimum
length depend on $n$. Put $r(n)=\ce{n^\alpha}$. In addition to cones
over linear forests, allow on $n$ vertices cones over a single
cycle of length at least $r(n)$ together with any number of isolated
vertices. This class is closed under taking subgraphs. Deleting an
isolated vertex can only decrease the length threshold. Any other
vertex deletion or an edge deletion leaves a cone over a linear
forest or an edgeless graph.

For large $n$, $3\le r(n)\le n-k+1$. The linear forests extend
as before, and every allowed cycle contributes at least $r(n)$
edges. A cone over a cycle of length $r(n)$ with the remaining
vertices isolated is maximal. Its edges force the core and the
cycle, and no further edge is permitted. Hence $\sat(n,\F)=r(n)$.

For each sufficiently large $\ell$ we have $r(\ell+k-2)\le\ell$.
Take the least $n\ge\ell+k-2$ with $r(n)>\ell$. The cone over an
$\ell$-cycle, padded with isolated vertices to order $n$, lies
outside the class. It has at least one isolated vertex, and deleting
any such vertex makes the cycle admissible because $r(n-1)\le\ell$.
Deleting any edge or any nonisolated vertex returns the graph to
the class as well. These are therefore minimal forbidden graphs
with isolated vertices for arbitrarily large $\ell$.
\end{proof}

We conclude by comparing extensions that avoid one specified
forbidden graph with extensions that avoid the whole family.
Theorems~\ref{thm:exact} and~\ref{thm:power} give the same criterion
for both questions when we are free to choose the family.

\begin{corollary}
Let $k\ge3$ and let $f$ be a nonnegative function on the positive
integers. The following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},ref=\roman*]
\item\label{crit:one}
There is a nonempty family $\F$ of $k$-graphs such that for each
$F\in\F$ and all sufficiently large $n$, every $n$-vertex
$\F$-free graph has an $F$-free extension with at least $f(n)$
edges. The threshold for $n$ may depend on $F$.
\item\label{crit:growth}
We have $f(n)=O(n^{k-\varepsilon})$ for some $\varepsilon>0$.
\item\label{crit:all}
There is an infinite antichain $\F$ of $k$-graphs without isolated
vertices such that every $\F$-free graph of sufficiently large
order $n$ has an $\F$-free extension with at least $f(n)$ edges.
\end{enumerate}
\end{corollary}
\begin{proof}
Assume~\textup{(\ref{crit:one})}. Apply this condition to the fixed
$F_*$ and the graphs $G_n$ of Theorem~\ref{thm:power}. We obtain
$f(n)=O(n^{k-\gamma})$, which proves~\textup{(\ref{crit:growth})}.
Given~\textup{(\ref{crit:growth})}, choose
$\max\{1,k-\varepsilon\}<\alpha<k$ and take the antichain in
Theorem~\ref{thm:exact}. Every $\F$-free graph has an
$\F$-saturated extension, which has at least $\fl{n^\alpha}\ge f(n)$
edges for large $n$. This gives~\textup{(\ref{crit:all})}, which
immediately implies~\textup{(\ref{crit:one})}.
\end{proof}

The family in~\textup{(\ref{crit:all})} may have to differ from
the one in~\textup{(\ref{crit:one})}. For example, take $\F$ to
consist of all two-edge $k$-graphs without isolated vertices, one
for each intersection size. Every $\F$-free graph has at most
one edge. Yet for any fixed $F\in\F$ and $n\ge k$, such a graph
extends to an $F$-free matching of size $\fl{n/k}$ if the edges
of $F$ intersect, and to an $F$-free full star if they are disjoint.

\par\bigskip
\noindent\textbf{Funding.}\enspace
This research did not receive any specific grant from funding agencies
in the public, commercial, or not-for-profit sectors.

\smallskip\noindent\textbf{Declaration of competing interest.}\enspace
The authors declare that they have no competing interests.

\smallskip\noindent\textbf{Data availability.}\enspace
All proofs are given in the paper. No external data or computer
verification is required.

\medskip\noindent
The authors used OpenAI's Codex to assist with developing and
checking mathematical arguments, checking references and editing
the English and \LaTeX{} text. The authors take responsibility
for the mathematical claims and the manuscript.

\phantomsection
\addcontentsline{toc}{section}{References}
\begingroup
\small
\setlength{\bibsep}{1.5pt plus 1pt minus 0.5pt}

\endgroup

\end{document}